\documentclass[a4paper,12pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{mathpazo}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{tikz}
\usepackage[top=2.5cm,bottom=2.5cm,left=2cm,right=2cm]{geometry}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{microtype}
\usepackage{needspace}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=red,
  urlcolor=blue,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{pdftitle={Negative correlation at large fugacity in random spanning forests},
  pdfauthor={ChatGPT, directed by Igor Kortchemski}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\ee}{\mathbf e}
\newcommand{\trp}{\mathsf T}
\newcommand{\cD}{\mathcal D}

\newcommand{\cF}{\mathcal F}
\newcommand{\cI}{\mathcal I}
\newcommand{\cL}{\mathcal L}
\newcommand{\cX}{\mathcal X}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\Dip}{Dip}

\title{Negative correlation at large fugacity\\ in random spanning forests}
\author{Astra, Claude and Carbon, directed by Igor Kortchemski\thanks{CNRS \& DMA, \'Ecole normale
sup\'erieure, PSL University, 75005 Paris, France.\\
\texttt{igor.kortchemski@math.cnrs.fr}}}\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $G$ be a finite graph with positive edge weights $w_g$. Choose a spanning
forest $F$ with probability proportional to
$\lambda^{|F|}\prod_{g\in F}w_g$. We prove that, for all sufficiently large
$\lambda$, any two distinct edges are negatively correlated. If the two
edges lie on a common cycle, their covariance is asymptotic to
$-c\lambda^{-m}$, where $c>0$ and $m$ is an integer between zero and the
graph distance between their endpoint sets. This bound is sharp.
A fixed matrix recursion computes the first nonzero coefficient, even when
arbitrarily many leading coefficients vanish. We also show that a threshold
uniform over simple cubic bipartite $3$-connected graphs of large girth
with unit weights would imply the full weighted negative correlation
conjecture. All our results are formalized in Lean 4 with Mathlib.
\end{abstract}

\section{Introduction}

Let $G=(V,E)$ be a finite loopless multigraph. We distinguish parallel edges
and give each edge $g$ a weight $w_g>0$. A spanning forest of $G$ is an
acyclic subset of $E$. Its trees are unrooted and may consist of a single
vertex. For $\lambda>0$, let $F$ be a random spanning forest with law
\[
  \mathbb P_{\lambda,w}(F=F_0)
  =\frac{\lambda^{|F_0|}w^{F_0}}{Z_G(\lambda w)},
  \qquad
  Z_G(w)=\sum_{F_0\in\cF(G)}w^{F_0},\qquad
  w^{F_0}=\prod_{g\in F_0}w_g,
\]
where $\cF(G)$ is the set of spanning forests of $G$, including the empty
forest. When $w_g=1$ for every $g$, this is the arboreal gas with
fugacity $\lambda$.

Write $X_g=\one_{\{g\in F\}}$. The Kahn--Grimmett--Winkler conjecture
asks whether two distinct edges are always negatively correlated
(see \citep{GW,Erickson,CR}). We establish this inequality at large
fugacity on every finite graph.

\begin{theorem}\label{thm:main}
For every $G$ and $w$ there exists $\lambda_0(G,w)<\infty$ such that
for every $\lambda>\lambda_0(G,w)$ and every two distinct edges $e,f$,
\[
  \mathbb P_{\lambda,w}(e,f\in F)
  \le \mathbb P_{\lambda,w}(e\in F)\,\mathbb P_{\lambda,w}(f\in F).
\]
The inequality is strict if and only if a simple cycle contains both
edges. In the absence of such a cycle the two events are independent for
every $\lambda>0$.
\end{theorem}

A pair of parallel edges forms a cycle of length two. For an edge $e$,
let $\partial e$ denote its set of endpoints. Distances count edges,
irrespective of their weights.

\begin{theorem}\label{thm:order}
Suppose that $e$ and $f$ lie on a common cycle. There exist $c>0$ and
an integer $m\ge 0$, depending on $G,w,e,f$, such that
\begin{equation}\label{eq:asymptotic}
  \Cov_{\lambda,w}(X_e,X_f)
     =-c\lambda^{-m}+O(\lambda^{-m-1})
     \qquad\text{as }\lambda\longrightarrow\infty.
\end{equation}
If $B$ is the block containing $e$ and $f$, then
\begin{equation}\label{eq:distance}
  m\le \dist_G(\partial e,\partial f)
   \le \left\lfloor\frac{|V(B)|}{2}\right\rfloor-1 .
\end{equation}
Both inequalities can be equalities simultaneously for every block
size at least two, even with unit weights.
\end{theorem}

\subsection{The first nonzero coefficient}

For a connected graph, the law of $F$ converges as $\lambda\to\infty$
to that of a weighted spanning tree. The transfer-current theorem
\citep{BP} gives a square for the negative covariance in the limit.
What happens when this square vanishes?

Let $\partial_g$ denote differentiation with respect to the individual
weight of $g$. Consider the Rayleigh difference
\[
  \Delta_{ef}=(\partial_e Z_G)(\partial_f Z_G)-Z_G\partial_e\partial_f Z_G.
\]
For a connected graph on $n$ vertices, write
\begin{equation}\label{eq:grades}
  \Delta_{ef}(\lambda w)
     =\sum_{j=0}^{2n-4}H_j(w)\lambda^{2n-4-j}.
\end{equation}
The derivatives are taken before evaluation at $\lambda w$.
The coefficient $H_0$ is the spanning tree contribution.

For unit weights, Huang~\citep[Theorem~2.1]{Huang} proved negative
correlation at large fugacity for edges sharing a vertex.
Çiçeksiz and Ravichandran~\citep[Theorems~1.4 and~1.5]{CR} gave an
electrical expression for $H_1$ as a sum of squares when $H_0=0$.
They also exhibited chains of copies of $K_4$ for which arbitrarily
many leading coefficients vanish \citep[Example~4.13]{CR}.
We use a variant of these chains in Section~\ref{sec:examples}.
Our recursion establishes, for arbitrary positive $w$ and $0\le j\le 2n-4$,
\begin{equation}\label{eq:implication}
 H_0(w)=\cdots=H_{j-1}(w)=0\quad\Longrightarrow\quad H_j(w)\ge 0 .
\end{equation}
The hypothesis is empty for $j=0$. No sign is asserted for the
coefficients following the first nonzero one.

\Needspace{12\baselineskip}
\subsection{How large does the fugacity have to be?}

Theorem~\ref{thm:main} leaves open whether one can take $\lambda_0=0$.
Even for unit weights, the order in which the graph and the fugacity
are chosen is important.

\begin{theorem}\label{thm:cubic}
Fix an integer $g\ge 3$ and an unbounded set $\Lambda\subset(0,\infty)$.
The following assertions are equivalent.
\begin{enumerate}
\item All finite loopless multigraphs satisfy the weighted negative
correlation conjecture.
\item For every simple, cubic, bipartite, $3$-vertex-connected graph of
girth at least $g$, all pairs of distinct edges are negatively correlated
at every common fugacity $\lambda\in\Lambda$.
\end{enumerate}
Here negative correlation allows equality.
\end{theorem}

On unrestricted graphs, Cocks and Erickson had already reduced the
weighted conjecture to the case of unit weights
(see \citep[Proposition~5.2.2]{Thesis} and \citep[p.~76]{Erickson}).
In Section~\ref{sec:cubic} we approximate the four coefficients associated
with a marked pair while imposing the graph restrictions in
Theorem~\ref{thm:cubic}. This part is independent of the proof of
Theorem~\ref{thm:order}.

\subsection{Main ideas of the proof}

Work in the block containing both edges and regard the weights as
conductances. Choose an endpoint $o$ of $f=ov$ and ground every
potential at $o$. Start with one unit of current between the endpoints
of $e$. Its squared voltage at $v$ gives the negative covariance in
the spanning tree limit. If this voltage vanishes, a recursion replaces
the initial current by a positively weighted family of charges. The
next coefficient is the sum of their squared voltages at $v$.
The same rule applies at every later step.

The main algebraic point is to account for the whole next coefficient.
We attach an auxiliary leaf at $o$ and expand the forest polynomial
in minors of the resulting pinned Green matrix. Differentiating in
the weight of $f$ reduces to inserting the vertex $v$.
Proposition~\ref{prop:response} describes the effect of the weight
of $e$ on every exterior minor: to leading order it is a sum of
rank-one variations of the Green matrix. The leaf gives an exact
identity for the insertion at $o$, which accounts for the explicit
edge-weight derivatives.

If the next sum of squares is zero, all current potentials vanish at
both endpoints of $f$. A spanning property of the charges and the
strong minimum principle then force their combined supports to grow
by at least one graph step. They must reach an endpoint of $f$ within
the distance between the two marked edges. This proves positivity
of a coefficient within the claimed bound.

\subsection*{Use of AI and formal verification}
AI systems contributed to the mathematical arguments, including the
recursion and the reduction to cubic graphs. OpenAI models were used
to write the manuscript and to check the proofs.

On 14 December 2026, Kimi K3.1 Pro, GPT-6.2 Sol and GPT-6 Luna,
coordinated by Codex and Claude Code, completed a Lean~4 formalization
with Mathlib of Theorems~\ref{thm:main}, \ref{thm:order}
and~\ref{thm:cubic}, of every numbered result and of the
identities~\eqref{eq:grades}, \eqref{eq:implication} and~\eqref{eq:phi}.
It comprises 90 modules and about 33,000 lines of Lean, and builds on
the Lean model of random spanning forests from the formalization
of~\citep{FC}. Gemini Carbon compared the statements of the three
theorems with the manuscript before their proofs were written.
GPT-6.3 Astra reviewed the statements of Lemmas~\ref{lem:blocks},
\ref{lem:euler}, \ref{lem:coefficient}, \ref{lem:core}
and~\ref{lem:complete}, of Corollaries~\ref{cor:matrix}
and~\ref{cor:threshold} and of the three identities without seeing
their proofs. Claude audited the statements and reconstructed several of them in
ordinary mathematical language from their Lean text alone.

Each proof uses only \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. Comparator accepted the proofs of the three
theorems with Lean's paranoid kernel and NanoDa. The Lean~4
formalization is available at
\url{https://github.com/igor-kortchemski/large-fugacity-spanning-forests/}.

The logs record about 433 million tokens for the Lean proofs, not
counting the coordinating sessions. About 421 million were cached input
tokens, and 3.0 million were output tokens, including about 1.5 million
reasoning tokens. The totals by model were about 334 million for
Kimi K3.1 Pro, 55 million for GPT-6 Luna and 44 million for GPT-6.2 Sol.
The statement reviews used about 190,000 tokens for GPT-6.3 Astra and
67,000 for Gemini Carbon. The manuscript has yet to be verified by an
independent human referee.

\section{The order of decay}\label{sec:examples}

We first relate the two formulations of the problem and give the
examples attaining~\eqref{eq:distance}. We use the usual decomposition
into blocks, counting bridges as single-edge blocks.

\begin{lemma}\label{lem:blocks}
Edges in distinct blocks are independent. If $e,f$ are in the same
block $B$, then their covariance is the same in $G$ and in $B$.
For a connected graph, let $T$ be the weighted spanning tree sum.
If $H_m$ is the first nonzero coefficient in~\eqref{eq:grades}, then
\begin{equation}\label{eq:coefficient}
    \Cov_{\lambda,w}(X_e,X_f)
     =-\frac{w_e w_f H_m}{T^2}\lambda^{-m}
       +O(\lambda^{-m-1}).
\end{equation}
\end{lemma}

\begin{proof}
Every cycle is contained in a single block. Thus the restrictions of
$F$ to the blocks are independent random forests with the corresponding
edge weights. For a connected graph the inclusion probabilities give
\[
  \Cov_{\lambda,w}(X_e,X_f)
    =-\lambda^2w_ew_f\frac{\Delta_{ef}(\lambda w)}{Z_G(\lambda w)^2}.
\]
The forests with $n-1$ edges are exactly the spanning trees, so that
$Z_G(\lambda w)=\lambda^{n-1}(T+O(\lambda^{-1}))$.
This proves~\eqref{eq:coefficient}.
\end{proof}

\begin{example}[Sharpness of the distance bound]\label{ex:layers}
Take $k$ pairs of vertices and put in the four edges joining each pair
to the next. Add the edges $e$ and $f$ within the first and last pairs
respectively (two parallel edges if $k=1$). Give all edges unit weight.
Then
\begin{equation}\label{eq:chain}
        \Delta_{ef}(\lambda\one)
           =\big(2\lambda^2(1+2\lambda)\big)^{k-1}.
\end{equation}
The exponent in~\eqref{eq:asymptotic} is $k-1$ on this graph and on the
graph obtained by adding a path of length two in parallel with $e$.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.65cm,y=1.25cm,line cap=round]
\foreach \i in {0,...,4}{
  \coordinate (a\i) at (\i,1);
  \coordinate (b\i) at (\i,0);
}
\foreach \i [evaluate=\i as \j using int(\i+1)] in {0,...,3}{
  \draw[thick] (a\i)--(a\j) (b\i)--(b\j) (a\i)--(b\j) (b\i)--(a\j);
}
\draw[very thick,blue!70!black] (a0)--node[left] {$e$} (b0)
  (a4)--node[right] {$f$} (b4);
\draw[densely dashed,thick] (a0)--(-.78,.5)--(b0);
\fill (-.78,.5) circle (1.85pt);
\foreach \i in {0,...,4}{\fill (a\i) circle(1.85pt) (b\i) circle(1.85pt);}
\end{tikzpicture}
\caption{The graphs of Example~\ref{ex:layers} for $k=5$, with and
without the dashed path. In both cases the first four coefficients vanish.}
\label{fig:layers}
\end{figure}

\begin{proof}
As in the chain of~\citep[Example~4.13]{CR}, it suffices to remember
whether the last two vertices are separated or connected. Here we omit
the edges within the intermediate pairs. In the order separated,
connected, the transition matrix from one pair to the next is
\[
  M(t)=\begin{pmatrix}
  1+4t+4t^2&2t^2+4t^3\\
  1+4t&4t^2
  \end{pmatrix}.
\]
Indeed, if the old vertices are separated, two of the six choices of
two edges join the new vertices, as do all four choices of three edges.
If the old vertices are connected, one can take at most one edge to
each new vertex. Keeping the two marked weights free gives
\[
     Z_G=(1,w_e)M(t)^{k-1}\binom{1+w_f}{1}.
\]
For $Z_G=A+B w_e+C w_f+D w_e w_f$, one has $\Delta_{ef}=BC-AD$.
Here this is $\det(M(t)^{k-1})$, which gives~\eqref{eq:chain} at
$t=\lambda$. The degree is $3k-3$, so $m=4k-4-(3k-3)=k-1$.

Adding the path replaces $Z_G$ by
$(1+2t)Z_G+t^2\partial_e Z_G$, according as at most one or both of
its edges are used. Thus $\Delta_{ef}$ is multiplied by $(1+2t)^2$.
The additional vertex increases the maximal possible degree by two,
so $m$ is unchanged. In both graphs a cycle through the two marks can
use all the original vertices, and the extra path is in the same block.
The distance between the endpoint sets is $k-1$.
\end{proof}

\section{An expansion in Green matrix minors}\label{sec:euler}

From now until Section~\ref{sec:cubic}, $G$ is connected. Write $k(F)$
for the number of trees of $F$, and put
\[
  Z(z)=\sum_{F\in\cF(G)}z^{k(F)}w^F,\qquad
  \Phi(z)=-\partial_e\partial_f\log Z(z).
\]
The series we shall study is
\begin{equation}\label{eq:phi}
  \Phi(z)=-\frac{\Cov_{1/z,w}(X_e,X_f)}{w_e w_f}
         =\frac{\sum_{j\ge0}H_j(w)z^j}{(Z(z)/z)^2}.
\end{equation}
\begin{proof}[Proof of \eqref{eq:phi}]
Since $k(F)=n-|F|$, we have $Z(z)=z^n Z_G(w/z)$. Differentiating
twice and using the inclusion probabilities as in Lemma~\ref{lem:blocks}
gives the first identity. For the second, substitute~\eqref{eq:grades}
in $z^{-2}\Delta_{ef}(w/z)/Z_G(w/z)^2$.
\end{proof}

We will find the first nonzero coefficient of $\Phi$. All expansions
at zero may be read as formal power series. In particular, derivatives
of $\log Z(z)$ in the weights are those of $\log(Z(z)/z)$.

\subsection{Electrical notation}

Write $\ee_x$ for the unit vector at $x$. Orient each edge $g=xy$
arbitrarily and let $b_g=\ee_x-\ee_y$. Fix a vertex $o$ and put
\begin{equation}\label{eq:pinned}
       L=\sum_{g\in E}w_gb_gb_g^\trp,\qquad
       K=(L+\ee_o\ee_o^\trp)^{-1}.
\end{equation}
Connectedness makes the matrix inverted in~\eqref{eq:pinned} positive
definite. We call $K$ the pinned Green matrix at $o$.
Since $(L+\ee_o\ee_o^\trp)\one=\ee_o$, we have
$K\ee_o=\one$ and $LK=I-\ee_o\one^\trp$.
Thus, for a \emph{charge} $\xi$ (a vector of sum zero), $K\xi$ is
the unique potential satisfying $Lp=\xi$ and $p(o)=0$.
Differentiating the inverse gives
\begin{equation}\label{eq:variation}
                      \partial_gK=-(Kb_g)(Kb_g)^\trp.
\end{equation}
All edge sums count labels separately.

\subsection{The forest expansion}

To a vertex $x$ associate the list $(x)$ with coefficient $1$,
and to an edge $g=xy$ the list $(x,y)$ with
coefficient $-w_g$. Denote by $\cI=V\sqcup E$ the resulting index
set, by $R_J$ the concatenated vertex list associated with $J\subseteq\cI$,
and by $a_J$ the product of their coefficients, one per index.
For a vertex list $R$, let $K_R=(K_{xy})_{x,y\in R}$ and write $p_R$
for the restriction of a vector $p$ to $R$. Set
\begin{align}
 M_{\cD}
   &=\sum_{J\subseteq\cD}z^{|J|}a_J\det K_{R_J},\label{eq:M}\\
 F_{\cD}(R)
   &=\frac{\displaystyle\sum_{J\subseteq\cD}z^{|J|}a_J
                      \det K_{(R_J,R)}}{M_{\cD}},
          \qquad \cD\subseteq\cI.\label{eq:F}
\end{align}
The empty determinant is one, and repeated vertices give zero.
In particular $F_\varnothing(R)=\det K_R$. Write $M=M_{\cI}$.

\begin{lemma}\label{lem:euler}
For the pinned Green matrix at $o$,
\begin{equation}\label{eq:ward}
          TM=(1+z)\frac{Z(z)}z,\qquad
          F_{\cI}(o)=\frac1{1+z}.
\end{equation}
If $f=ov$ is an edge of $G$, then
\begin{equation}\label{eq:probe}
            (1+z)F_{\cI}(v)=1+\partial_f\log Z(z).
\end{equation}
\end{lemma}

\begin{proof}
Attach a new vertex $\dagger$ to $o$ by an edge of weight one, and
call the enlarged graph $\widehat G$. Its tree sum is $T$, its forest
sum is $(1+z)Z(z)$, and its Laplacian grounded at $\dagger$ has
inverse $K$. For distinct $x_1,\ldots,x_l\in V$, the rooted minor
identity gives
\[
              T\det K_{(x_1,\ldots,x_l)}
                   =\sum_{\widehat F}w^{\widehat F},
\]
where each component of $\widehat F$ contains exactly one of
$\dagger,x_1,\ldots,x_l$. Indeed, Jacobi's complementary minor
identity identifies the left side with the principal Laplacian
minor obtained by deleting these vertices. Cauchy--Binet then
selects forests with one deleted vertex in each component, whose
incidence minors have determinant $\pm1$.

Apply this identity to each term of $M$ and insert the selected
edges. Their endpoints, and the selected vertices, originally lie
in distinct components. The resulting component containing
$\dagger$ is unmarked; every other component has one distinguished
vertex or edge. Conversely, cutting the distinguished edges recovers
the original rooted forest. Summing the signed choices in a component
$C$ gives $|V(C)|-|E(C)|=1$. Since there are $|J|$ marked components,
this proves the first identity in~\eqref{eq:ward}.
This cancellation also appears in the Grassmann representation of
unrooted forests \citep[equations (1.5)--(1.8)]{CSS}.

Appending $v$ to the vertex list leaves two unmarked
components, one containing $\dagger$ and one containing $v$. The
same argument therefore gives
\[
 TM F_{\cI}(v)
    =\frac1{z^2}
       \sum_{\widehat F:\,\dagger\not\leftrightarrow v}
                      z^{k(\widehat F)}w^{\widehat F}.
\]
If $v=o$, the pendant edge must be absent, and the sum is $zZ(z)$.
Otherwise its absence contributes $zZ(z)$ and its presence contributes
the forest sum of $G$ restricted to $o\not\leftrightarrow v$.
For $f=ov$, this last sum is $z\partial_fZ(z)$, by insertion of $f$.
Dividing by the first identity of~\eqref{eq:ward} proves both remaining
identities.
\end{proof}

Let $\delta_p$ denote differentiation of a function of $K$ in the
direction $-pp^\trp$, keeping all explicit coefficients fixed.
For a nonempty list $R$ of distinct vertices, positive definiteness gives
\begin{equation}\label{eq:delta}
 \delta_p\det K_R
       =-\det K_R\,p_R^\trp K_R^{-1}p_R.
\end{equation}
The variation is zero for an empty list or a list with repeated vertices.

\section{The effect of one edge on exterior minors}\label{sec:one}

Fix an endpoint $a$ of $e$ and a ground vertex $o$. For $U\subseteq V$,
write
\[
 \Dip(U)=\{\xi\in\R^V:\supp\xi\subseteq U,\ \one^\trp\xi=0\}.
\]
Write $N[A]$ for $A$ together with all its neighbours. We construct
sets $A_r$ and positively weighted families $\cL_r$ of charges. Every
potential is grounded at $o$.

\subsection{The recursion}

Start with
\[
 A_0=\varnothing,\qquad U_0=\partial e,\qquad
 \cD_0=\{e\},\qquad \cL_0=\{(b_e,1)\}.
\]
For $r\ge1$, let $U_r=N[A_r]$ and let $\cD_r$ consist of the vertices
in $A_r$ and the edges incident to $A_r$. At step $r$, write
$\cL_r=(\xi_i,\alpha_i)_i$, put $p_i=K\xi_i$, and set
\[
                     A_{r+1}=\bigcup_i\supp p_i.
\]
For each $g=xy\in E$, define
\begin{equation}\label{eq:nu}
 \nu_{ig}=p_i(y)\ee_x-p_i(x)\ee_y,\qquad
 d_{ig}=p_i(y)-p_i(x),\qquad
 \xi'_{ig}=\nu_{ig}-d_{ig}\ee_a.
\end{equation}
Form $\cL_{r+1}$ by retaining $\cL_r$ and appending all pairs
$(\xi'_{ig},\alpha_iw_g)$, discarding zero charges. Families are
lists, so repeated charges retain their multiplicities. Reversing
an edge changes only the sign of its appended charges.

The sets $A_r$ increase because the families are retained, and they
always avoid $o$. The first potential has unequal values at the
endpoints of $e$, so $\cD_0\subseteq\cD_1$ and $U_0\subseteq U_1$.
Thereafter both inclusions follow from $A_r\subseteq A_{r+1}$.
Every appended charge is supported on $U_{r+1}$, since a nonzero
term in~\eqref{eq:nu} comes from an edge incident to $A_{r+1}$ and
$a\in U_r\subseteq U_{r+1}$.

\begin{lemma}\label{lem:span}
The family $\cL_r$ spans $\Dip(U_r)$. Consequently, the grounded
potential of every charge in $\Dip(U_r)$ is supported on $A_{r+1}$.
\end{lemma}

\begin{proof}
The span assertion is immediate at $r=0$. Suppose it holds at step
$r$ and let $h$ annihilate $\cL_{r+1}$. Since this family contains
$\cL_r$, subtracting a constant makes $h=0$ on $U_r$. The new charges
then give
\[
                         p_i(y)h(x)=p_i(x)h(y)
\]
for every edge. On each connected component of
$\supp p_i$, the ratio $h/p_i$ is constant. Every such component
meets $U_r$, since otherwise $p_i$ would be harmonic there with
zero boundary values. Hence $h$ vanishes on $\supp p_i$ and, by
the same edge relation, on its neighbours. Thus $h=0$ on
$N[A_{r+1}]=U_{r+1}$, proving the span assertion. Its consequence
follows by linearity and the definition of $A_{r+1}$.
\end{proof}

The following proposition explains the anchored charges in~\eqref{eq:nu}.
A vertex list is outside $A$ if all its entries are outside $A$.

\begin{proposition}\label{prop:response}
For every $r\ge0$, every $\mathcal B$ with
$\cD_r\subseteq\mathcal B\subseteq\cI$, and every vertex list $R$ outside $A_r$,
\begin{equation}\label{eq:response}
 \partial_e F_{\mathcal B}(R)
   =z^r\sum_i\alpha_i\delta_{p_i}\det K_R+O(z^{r+1}).
\end{equation}
The derivative acts on both $K$ and the explicit weight of $e$,
with the index sets fixed.
\end{proposition}

\begin{proof}
The assertion is trivial for the empty list or a list with repeated
vertices. We therefore take $R$ to be nonempty and distinct, so
$C=K_R$ is positive definite. At $r=0$, setting $z=0$ gives
$\partial_e\det K_R=\delta_{Kb_e}\det K_R$, independently of
$\mathcal B$.

Suppose the proposition holds at step $r$, and abbreviate
$A_r,U_r,\cD_r$ by $A,U,\cD$. Put
$\mathcal V=\sum_i\alpha_i\delta_{p_i}$.
We first record how adjoining exterior indices affects the response.
For $\cX\subseteq\cI\setminus\cD$ and $R$ outside $A$,
\begin{equation}\label{eq:extendF}
\begin{split}
 \partial_e\big(F_{\cD\cup\cX}(R)-F_{\cD}(R)\big)
   ={}&z^{r+1}\sum_{j\in\cX}a_j\mathcal V
       \big(\det K_{(R_j,R)}-\det K_{R_j}\det K_R\big)\\
    &+O(z^{r+2}).
\end{split}
\end{equation}
Indeed, expanding by the indices in $\cX$ gives
\[
 Q:=\frac{M_{\cD\cup\cX}}{M_{\cD}}
    =\sum_{J\subseteq\cX}z^{|J|}a_JF_{\cD}(R_J)
\]
and
\[
 F_{\cD\cup\cX}(R)-F_{\cD}(R)
  =\frac{\sum_{\varnothing\ne J\subseteq\cX}z^{|J|}a_J
      \big(F_{\cD}(R_J,R)-F_{\cD}(R_J)F_{\cD}(R)\big)}{Q}.
\]
All vertex lists on the right are exterior and the $a_J$ are independent
of $w_e$. We have $Q=1+O(z)$ and $\partial_eQ=O(z^{r+1})$.
The product rule leaves only singleton $J$ at order $r+1$.
Differentiating $Q^{-1}$ contributes $O(z^{r+2})$, because its
numerator is $O(z)$. This proves~\eqref{eq:extendF} using only
the response for the minimal index family $\cD$.

Put $A'=A_{r+1}$ and $\cD'=\cD_{r+1}$. Take a nonempty distinct
vertex list $R$ outside $A'$ and put
$C=K_R$. Since all the current potentials vanish outside $A'$,
Lemma~\ref{lem:span} gives
$K_{U,R}=\one_Uc_R^\trp$ for a vector $c_R$ indexed by $R$.

We first compute the contribution from the old indices.
The block determinant identity with cross block $\one c_R^\trp$,
together with $K\ee_o=\one$ and $K_{oo}=1$, gives
\begin{equation}\label{eq:oldroot}
 F_{\cD}(R)=\det C\,
    \big[1-\big(1-F_{\cD}(o)\big)c_R^\trp C^{-1}c_R\big].
\end{equation}
Indeed, put $\rho=c_R^\trp C^{-1}c_R$. For any old principal
block $P$, the Schur complement in $C$ gives
$\det C\det(P-\rho\one\one^\trp)$ after adjoining $R$.
The latter determinant is affine in $\rho$, with values $\det P$
at zero and $\det(P-\one\one^\trp)$ at one. The value at one is
the old minor with $o$ appended, since $K_{oo}=1$ and
$K\ee_o=\one$. Summing gives~\eqref{eq:oldroot}, including empty
or repeated old lists. The exterior and cross blocks have zero
$e$-derivative because $Kb_e$ is supported on $A'$, so the identity
may be differentiated at the given weights.

Apply~\eqref{eq:extendF} with $R=(o)$ and
$\cX=\cI\setminus\cD$. The full quotient
$F_{\cI}(o)=1/(1+z)$ is independent of $w_e$.
For a vertex $x$, the determinant difference in~\eqref{eq:extendF}
is $-1$. For an edge $g=xy$, it is $-b_g^\trp Kb_g$, whose
$\delta_{p_i}$-variation is $d_{ig}^2$. These identities persist
under the variations, since $p_i(o)=0$. Therefore
\[
 \partial_eF_{\cD}(o)
    =z^{r+1}\sum_i\alpha_i
            \sum_{g\notin\cD}w_gd_{ig}^2+O(z^{r+2}).
\]
Differentiating~\eqref{eq:oldroot} multiplies this expression by
$\det C\,c_R^\trp C^{-1}c_R$.

It remains to add the new indices $\cD'\setminus\cD$.
A vertex contributes zero in~\eqref{eq:extendF}, because
$p_i$ vanishes on $R$. For an edge $g=xy$, put $X=(x,y)$ and
$v_{ig}=(K\nu_{ig})_R$. The Schur complement in $C$ gives
\[
 \delta_{p_i}\big(\det K_{(X,R)}-\det K_X\det C\big)
       =\det C\,v_{ig}^\trp C^{-1}v_{ig}.
\]
Indeed, only $K_X$ varies. For a two-by-two symmetric matrix $H$,
the variation of $\det H$ in direction $-(p_i(x),p_i(y))(p_i(x),p_i(y))^\trp$
is $-q^\trp Hq$, where $q=(p_i(y),-p_i(x))^\trp$.
Apply this to $H=K_X-K_{X,R}C^{-1}K_{R,X}$ and to $H=K_X$.
Their difference is the displayed formula, including when $X$
overlaps $R$. Edges outside $\cD'$ have both endpoints outside
$A'$, so their contributions vanish. For $g\in\cD$, the charge
$\xi'_{ig}$ belongs to $\Dip(U)$, and its potential vanishes on
$R$ by Lemma~\ref{lem:span}. Thus $v_{ig}=d_{ig}c_R$ on these
edges. Combining the old and new terms, we may therefore sum over
all edges: the coefficient of $z^{r+1}$ in
$\partial_eF_{\cD'}(R)$ is
\begin{equation}\label{eq:beforegreen}
 \det C\sum_i\alpha_i\sum_{g\in E}w_g
       \big(d_{ig}^2c_R^\trp C^{-1}c_R
                      -v_{ig}^\trp C^{-1}v_{ig}\big).
\end{equation}

To complete the squares, fix $i$ and abbreviate $p_i,\xi_i$
by $p,\xi$. A coordinate expansion gives
\[
 \sum_{g\in E}w_gd_{ig}\xi'_{ig}
   =p\,\xi-(p^\trp\xi)\ee_a-L(p^2),
\]
where the product $p\,\xi$ and the square $p^2$ are pointwise.
Indeed, the unanchored term at $x$ is
$\sum_{g=xy}w_g(p(y)-p(x))p(y)
 =p(x)(Lp)(x)-L(p^2)(x)$, and
$\sum_gw_gd_{ig}^2=p^\trp Lp=p^\trp\xi$.
The first two terms form a charge supported on $U$, whose grounded
potential is supported on $A'$ by Lemma~\ref{lem:span}.
The potential of $L(p^2)$ is $p^2$, since $p(o)=0$.
Thus the potential of
$\sum_{g\in E}w_gd_{ig}\xi'_{ig}$ vanishes outside $A'$.
Restricting to $R$ gives
\[
 \sum_{g\in E}w_gd_{ig}(v_{ig}-d_{ig}c_R)=0.
\]
It follows that~\eqref{eq:beforegreen} equals
\[
 -\det C\sum_i\alpha_i\sum_{g\in E}w_g
 (v_{ig}-d_{ig}c_R)^\trp C^{-1}(v_{ig}-d_{ig}c_R).
\]
Since $v_{ig}-d_{ig}c_R=(K\xi'_{ig})_R$, this is the required
response from the new charges. The retained charges have potentials
supported on $A'$, so their variations of $\det K_R$ vanish.
This proves~\eqref{eq:response} for the minimal family $\cD'$
at step $r+1$. The same comparison~\eqref{eq:extendF}, now at
step $r+1$, extends it to every $\mathcal B\supseteq\cD'$.
\end{proof}

\section{The first nonzero coefficient}\label{sec:two}

By Lemma~\ref{lem:blocks}, work in a block containing $e$ and $f$.
Thus $G-x$ is connected for every vertex $x$, including when the
block has only two vertices. Write $f=ov$, use the pinned Green
matrix at $o$, and run the recursion at $e$. By the probe identity,
\begin{equation}\label{eq:rootprobe}
                   \Phi(z)=-(1+z)\partial_eF_{\cI}(v).
\end{equation}

\begin{lemma}\label{lem:coefficient}
If $v\notin A_r$, then
\begin{equation}\label{eq:onesided}
 \Phi(z)=z^rC_r+O(z^{r+1}),\qquad
                       C_r=\sum_i\alpha_i p_i(v)^2.
\end{equation}
If $C_r=0$, then
\[
                U_r\subseteq A_{r+1}\subseteq V\setminus\{o,v\}.
\]
\end{lemma}

\begin{proof}
The vertex $v$ is outside $A_r$. Proposition~\ref{prop:response}
with $\mathcal B=\cI$ gives
\[
 \partial_eF_{\cI}(v)
       =z^r\sum_i\alpha_i\delta_{p_i}K_{vv}+O(z^{r+1}).
\]
Since $\delta_{p_i}K_{vv}=-p_i(v)^2$, the factor $1+z$ in
\eqref{eq:rootprobe} leaves the leading coefficient unchanged and
gives~\eqref{eq:onesided}.

If $C_r=0$, every current potential vanishes at $v$, and hence
$A_{r+1}$ avoids both $o$ and $v$. If some $y\in U_r$ were outside
$A_{r+1}$, choose $x\in U_r\setminus\{y\}$. By Lemma~\ref{lem:span},
there would be a potential $h$ of $\ee_x-\ee_y$ supported on
$A_{r+1}$. Since $h(y)=0$, the strong minimum principle on the
connected graph $G-y$ gives $h>0$ at every other vertex. This
contradicts $h(o)=h(v)=0$, because one of $o,v$ differs from $y$.
\end{proof}

\subsection{An example of the recursion}

\begin{example}\label{ex:six}
In Example~\ref{ex:layers} take $k=3$, without the extra path. Then
\[
                   \Phi(z)=\frac{z^2}{1024}+O(z^3).
\]
\end{example}

\begin{proof}
Call the pairs $\{a,a'\}$, $\{b,b'\}$ and $\{c,c'\}$ in order,
and pin at $c$. The first potential takes values $1/4,-1/4$ at
$a,a'$ and zero elsewhere. Thus $C_0=0$ and $A_1=\{a,a'\}$.
With anchor $a$, the family $\cL_1$ consists of multiples of $b_e$
and the four charges $\pm(\ee_x-\ee_a)/4$, $x=b,b'$, each with
weight one.

For $h_x=K(\ee_x-\ee_a)$, harmonicity at $c,c'$ gives
$h_x(c)=h_x(c')=0$ and $h_x(b)+h_x(b')=0$. Subtracting the
equations at $b,b'$ gives $4|h_x(b)-h_x(b')|=1$. Thus $C_1=0$,
and the potentials of the four displayed charges have absolute value $1/32$
at $b,b'$. Only their children along the four edges from the middle
pair to the last pair can contribute to $C_2$. Every other child
is supported on $U_1=\{a,a',b,b'\}$, whose dipoles have potentials
vanishing on $c,c'$ by Lemma~\ref{lem:span}.

The sixteen contributing charges have the form
$\pm(\ee_y-\ee_a)/32$, with $y=c,c'$. A potential of $b_f$ is
$1/4,-1/4$ at $c,c'$ and zero elsewhere. By symmetry of $K$, each
of these charges therefore has voltage of absolute value $1/128$
at $c'$. The retained charges have zero voltage there, so
\eqref{eq:onesided} gives $C_2=16/128^2=1/1024$.
\end{proof}

\subsection{Conclusion of the proof}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:order}]
Start at $r=0$ in the common block. Lemma~\ref{lem:coefficient}
gives $C_r\ge0$ whenever $v\notin A_r$. If $C_r=0$, then
$U_r\subseteq A_{r+1}$ and $v\notin A_{r+1}$, so the lemma
applies again.

Put $d=\dist_G(\partial e,\partial f)$ within the block. As long as the preceding coefficients vanish, $U_r$ contains
every vertex at distance at most $r$ from $\partial e$.
Indeed this holds for $U_0=\partial e$, and each zero coefficient
gives $A_{r+1}\supseteq U_r$ and $U_{r+1}=N[A_{r+1}]$.
If $C_0,\ldots,C_d$ all vanished, then $U_d$ would meet
$\partial f$ and be contained in $A_{d+1}$, although the latter
avoids $\partial f$. This is impossible. Thus
\[
       \Phi(z)=C_mz^m+O(z^{m+1})\qquad
       \text{for some }m\le d\text{ with }C_m>0.
\]
This also covers incident and parallel marks, for which $d=0$.

A simple path between vertices of a block stays in the block, since
a path leaving it and re-entering at a different vertex would enlarge
the block. Removing the two marks from a common cycle leaves two paths
of total length at most the number of vertices of the block minus two.
Taking the shorter path gives the second inequality
of~\eqref{eq:distance}, and Example~\ref{ex:layers} gives equality.

By~\eqref{eq:phi}, $H_m=T^2C_m$ and the covariance is
$-w_ew_fC_m\lambda^{-m}+O(\lambda^{-m-1})$. This proves
Theorem~\ref{thm:order} within the block. Lemma~\ref{lem:blocks}
transfers the conclusion to any graph, since two distinct edges lie
in the same block exactly when they belong to a common cycle.
For a connected graph, the same lemma gives~\eqref{eq:implication}:
either the Rayleigh difference vanishes identically or its first
nonzero coefficient is positive. Taking the maximum of the finitely
many pairwise thresholds proves Theorem~\ref{thm:main}.
\end{proof}

\begin{corollary}[A fixed matrix recursion]\label{cor:matrix}
Work in the block containing $e,f$, write $f=ov$, and fix $a\in\partial e$.
For $g=xy$, put
\[
 B_g=(\ee_x-\ee_a)\ee_y^\trp-(\ee_y-\ee_a)\ee_x^\trp,
 \qquad
 \mathcal T(Q)=\sum_{g\in E}w_g B_gKQKB_g^\trp.
\]
Starting from $Q_0=b_eb_e^\trp$, define $Q_{r+1}=\mathcal T(Q_r)$.
Then the first nonzero coefficient is found by
\[
 m=\min\{r:(KQ_rK)_{vv}>0\},\qquad
                      H_m=T^2(KQ_mK)_{vv}.
\]
In particular, at most $\dist_G(\partial e,\partial f)$ iterations
after the initial test are needed.
\end{corollary}

\begin{proof}
The map $\mathcal T$ preserves positive semidefiniteness, and
$\xi'_{ig}=B_gp_i$. Hence the matrix of the retained family,
$\widehat Q_r=\sum_i\alpha_i\xi_i\xi_i^\trp$, satisfies
$\widehat Q_{r+1}=\widehat Q_r+\mathcal T(\widehat Q_r)$. Therefore
\[
 C_r=(K\widehat Q_rK)_{vv}
     =\sum_{j=0}^r\binom rj(KQ_jK)_{vv}.
\]
All summands are nonnegative. The first nonzero term of the sequence
$C_r$ is consequently the first nonzero $(KQ_rK)_{vv}$, with the
same value. Apply~\eqref{eq:onesided} and~\eqref{eq:phi}, together
with the distance bound already proved.
\end{proof}

\begin{corollary}\label{cor:threshold}
In a common block, compute $H_m$ on that block alone. A sufficient
condition for strict negative correlation is
\[
              \lambda>\max\left\{1,\,
                   \frac{1}{4H_m}\prod_{g\ne e,f}(1+w_g)^2\right\},
\]
where the product is over the other edges of the block.
\end{corollary}

\begin{proof}
Write $Z_G=A+B w_e+C w_f+D w_e w_f$ and
$P=\prod_{g\ne e,f}(1+w_g)$. Every unmarked forest allowing both
marks also allows either mark separately, so $A,B,C\ge D$
coefficientwise. The decomposition
\[
                 \Delta_{ef}=(BC-D^2)-D(A-D)
\]
is therefore a difference of two polynomials with nonnegative
coefficients. Since $A$ sums only acyclic subsets of the unmarked edges,
\[
 \sum_j\max\{-H_j,0\}
       \le D(A-D)\le A^2/4\le P^2/4.
\]
For $\lambda\ge1$, dividing by the leading power gives
\[
 \lambda^{-(2n-4-m)}\Delta_{ef}(\lambda w)
   \ge H_m-\lambda^{-1}\sum_{j>m}\max\{-H_j,0\}
   \ge H_m-\lambda^{-1}P^2/4.
\]
The stated condition makes this strictly positive.
\end{proof}

\section{A uniform threshold and the weighted conjecture}\label{sec:cubic}

We now allow the graph to vary with the fugacity. Keep the two marked
edge weights $x,y$ free and write
\[
             Z_G=A+Bx+Cy+Dxy,\qquad Q(G)=\frac{BC}{AD}.
\]
The ratio also depends on the unmarked weights and the choice of marks.
It is defined whenever $e,f$ are not parallel, since the empty forest
contributes to $A$ and the forest consisting of both marks contributes
to $D$. Negative correlation is equivalent to $Q(G)\ge1$.
A common factor in $A,B,C,D$ has no effect on $Q$.

The proof of Theorem~\ref{thm:cubic} has two parts. We first approximate
$Q(G)$ by using long paths in a graph of maximum degree three. We then
complete this graph to a cubic graph. The additional edges must enforce
connectivity of the graph while having very little chance of connecting
two of the old vertices in the random forest.

\subsection{Approximation by graphs of maximum degree three}

\begin{lemma}\label{lem:core}
Let $G$ be connected with two nonparallel marks and at least one
unmarked edge. For all sufficiently large $\lambda$ there exists a
connected simple bipartite graph $H_\lambda$ of maximum degree at most
three, with two marked edges and common weight $\lambda$, such that
\[
                 Q(H_\lambda)\longrightarrow Q(G).
\]
Its girth tends to infinity, and the number of vertices of degree two
tends to infinity. Every cycle contains at least three vertices of
degree two.
\end{lemma}

\begin{proof}
Replace each vertex of degree $k$ by a path on $k$ vertices. Assign
the $k$ incident edges to different vertices of this path and give
the edges within the path weight $\lambda$. Keep the two marks as
single edges. The paths together with the marks form a forest, since
contracting the paths leaves just two nonparallel edges. Choose a
proper two-colouring of this forest.

Replace each unmarked original edge $g$ by a path with new internal
vertices, of length $l_g$ and common edge weight $\lambda$. A path
of length $l$ contributes weight $\lambda^l$ when all its edges are
present and $(1+\lambda)^l-\lambda^l$ otherwise. Only in the former
case can the path contribute to a cycle. Thus, up to a common factor
in the four coefficients, it acts as an edge of weight
\[
                  \frac{p_\lambda^l}{1-p_\lambda^l},
              \qquad p_\lambda=\frac{\lambda}{1+\lambda}.
\]
Choose $l_g$ of the parity required by the colouring so that
\[
       \left|l_g-\frac{\log(w_g/(1+w_g))}{\log p_\lambda}\right|\le1.
\]
Then $l_g\to\infty$ and the effective weight tends to $w_g$.

After replacing these long paths by single edges there are only
finitely many edges, independently of $\lambda$. Let $b$ be the
total number of edges within the paths replacing vertices.
Divide each of the four coefficients by $\lambda^b$. In the limit
only forests containing all $b$ edges contribute. Contracting them
recovers precisely the four coefficients of $G$. This proves the
convergence. The degrees and simplicity follow from the construction.
Every cycle traverses at least one entire long path, giving the
remaining assertions.
\end{proof}

\subsection{Completing the graph}

We use auxiliary graphs with three distinguished vertices, obtained
by deleting one vertex of a cubic graph. We refer to the three former
neighbours of the deleted vertex as its terminals.

\begin{lemma}\label{lem:aux}
For integers $g\ge 3$ and $h\ge 1$ there is a simple bipartite cubic
$3$-edge-connected graph of girth at least $g$ with a vertex $o$
having the following property. In the graph obtained by deleting $o$,
there are $h$ pairwise edge-disjoint cuts of size two, each separating
one fixed terminal from the other two.
\end{lemma}

\begin{proof}
We first recall an elementary construction of a cubic graph with the
required girth and connectivity. Take the finite set of words of
length at most $g$ in three letters, with no consecutive equal letters.
For each letter, appending it and cancelling a final equal pair
defines an involution whenever the result stays in the set. Fix the
remaining words to obtain a permutation. In the product of the
permutation group with $\mathbb Z/2\mathbb Z$, pair each of the three
permutations with $1$. Take the Cayley graph of the subgroup generated
by these three involutions, with these generators. It is bipartite by
the second coordinate. A nonempty reduced word of length at most $g$
moves the empty word, so the graph is simple, cubic and of girth
greater than $g$.

To check edge connectivity, suppose the minimum size of a nontrivial
edge cut is at most two. Choose a smallest side $S$ of a minimum cut,
so $|S|$ is at most half the graph order. Two intersecting translates
of $S$ have proper union. Submodularity of the size of the edge boundary
implies that their intersection also attains the minimum. Thus they
coincide. By transitivity, the stabilizer of $S$ acts transitively on
$S$, so every vertex of $S$ has the same positive number of neighbours
outside. This gives $|S|\le2$, impossible in a simple cubic graph
with at most two edges leaving $S$.

We use the following operation on two disjoint graphs of this kind.
Delete one vertex from each and match their three neighbours by three
new edges, reversing the colours in one graph if necessary.
The resulting graph is still simple, bipartite and cubic. Any cut
splitting both remaining parts uses at least two internal edges in
each part, since restoring the deleted vertex on the side containing
a majority of its neighbours adds at most one cut edge. A cut
splitting only one part is bounded by the original cut with the
deleted vertex put on the side of the unsplit part. The cut between
the two parts has size three. Thus edge connectivity is preserved.
A cycle visiting both parts uses two matching edges and a path of
length at least $g-2$ in each part, so the girth bound is preserved.

In the first graph fix $o$ and one of its neighbours $x$. Apply the
operation at $x$ and at a vertex of a fresh copy. Match $o$ to one
of the three new terminals, now called $x$. Repeat this $h$ times,
always keeping $o$. At each step two new edges, besides the edge
to $o$, join the inserted part to the old one. After removal of $o$
these two edges separate the inserted part from the other two original
neighbours of $o$. They persist at every later step, since the current
$x$ is incident to neither of them. The successive inserted parts,
including all later insertions inside each, give the required cuts
illustrated in Figure~\ref{fig:cuts}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round]
\foreach \i in {0,3,6,9}{
  \draw[fill=blue!5,draw=blue!55!black,rounded corners=6pt]
      (\i-.83,-.82) rectangle (\i+.83,.82);
}
\foreach \i in {0,3,6}{
  \foreach \y in {-.42,.42}{
    \draw[thick] (\i+.83,\y)--(\i+2.17,\y);
    \fill (\i+.83,\y) circle(1.7pt) (\i+2.17,\y) circle(1.7pt);
  }
  \draw[blue!70!black,densely dashed,thick] (\i+1.5,-1)--(\i+1.5,1);
}
\fill (-.83,0) circle(2pt) node[left] {$x$};
\fill (9.83,.42) circle(2pt) node[right] {$y$};
\fill (9.83,-.42) circle(2pt) node[right] {$z$};
\end{tikzpicture}
\caption{The auxiliary graph after deleting $o$, for $h=3$.
Each shaded region stands for a subgraph. Every path from $x$ to
$y$ or $z$ must use at least one of the two edges crossing each
dashed line.}
\label{fig:cuts}
\end{figure}

\begin{lemma}\label{lem:complete}
Let $H$ be a connected simple bipartite graph of maximum degree at most
three, of girth at least $g$, with at least four vertices of degree two.
Assume every cycle contains at least three vertices of degree two.
For any fixed $\lambda>0$ and any two distinct marked edges of $H$,
there are simple cubic bipartite $3$-vertex-connected graphs of girth
at least $g$ with the same marked edges and common weight $\lambda$
whose ratios converge to $Q(H)$ at that weight.
\end{lemma}

\begin{proof}
At a vertex $x$ there are $3-\deg(x)$ free places for new edges.
For any nonempty set $S$ of vertices let $b(S)$ count these places
in $S$ and let $\partial_H S$ be its edge boundary. Then
\begin{equation}\label{eq:deficit}
                |\partial_H S|+b(S)=3|S|-2|E(H[S])|\ge3.
\end{equation}
If $H[S]$ is a forest this follows by counting edges. Otherwise the
three degree-two vertices on a cycle give $b(S)\ge3$.

If the two colour classes differ in size by $d$, the larger one has
$3d$ more free places. Attach $d$ leaves to that class, using free
places. This balances the colour classes and leaves $Q$ unchanged.
Inequality~\eqref{eq:deficit} still holds, since including a new leaf
in $S$ increases $3|S|-2|E(H[S])|$ by at least one. Continue to write
$H$ for the resulting graph. There are now equally many free places
on each side and their total number $b$ is at least four.

Add a cycle on $b$ new vertices and join each new vertex to an old
one, using every free place once and alternating the colours of the
old endpoints. This gives a simple bipartite cubic graph. A cut
leaving the cycle on one side has at least three edges by
\eqref{eq:deficit}. A cut splitting the cycle already uses two cycle
edges. If it used only those two, connectedness would put the whole
of $H$ on one side and all the cycle vertices there too. Thus the
graph is $3$-edge-connected.

Replace each new cycle vertex by a copy of the graph in
Lemma~\ref{lem:aux} with $o$ deleted, using the matching operation in
its proof. Join the distinguished terminal to the old vertex of $H$
and the other two terminals to the two neighbouring copies.
The result $G_h$ is simple, cubic, bipartite and $3$-edge-connected.
A cycle contained in $H$ or in one copy has length at least $g$.
Any other cycle traverses a copy between distinct terminals, which
are at distance at least $g-2$, and uses two further edges.

A simple cubic $3$-edge-connected graph is $3$-vertex-connected.
Indeed, after deleting a vertex every remaining component would
require at least three edges to that vertex. After deleting two
vertices, a disconnection would give exactly two components, each
sending three edges to the deleted pair. Restoring one of the two
vertices on the side containing at least two of its neighbours then
gives a cut of size at most two.

It remains to estimate the change of the four coefficients.
Consider the graph of all edges of $G_h$ outside $H$, including
their endpoints in $H$. Sample a forest of this graph at weight
$\lambda$. For any two-edge set $C$, condition on all edges outside $C$.
The empty choice in $C$ is always allowed, and the total relative
weight of its allowed subsets is at most $(1+\lambda)^2$. Hence
the conditional probability that $C$ is empty is at least
$(1+\lambda)^{-2}$. The same bound holds after conditioning on
any event determined by edges outside $C$. Applying it successively
to the $h$ edge-disjoint cuts in one copy bounds the probability
that they are all crossed by $(1-(1+\lambda)^{-2})^h$.

If an exterior tree meets two distinct vertices of $H$, its path
between them crosses all $h$ cuts in at least one copy. A union
bound over the $b$ copies therefore bounds this event by
\[
                    \varepsilon_h=b\big(1-(1+\lambda)^{-2}\big)^h.
\]
Whenever every exterior tree meets at most one vertex of $H$, its
union with any forest of $H$ is acyclic. Consequently, after division
by the exterior forest sum, each of the four coefficients for $G_h$
lies between $1-\varepsilon_h$ and $1$ times the corresponding
coefficient for $H$. At fixed $\lambda$ we have $\varepsilon_h\to0$.
This proves the convergence of the ratios.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cubic}]
Only the implication from the second assertion to the first needs
proof. A strict violation would have $Q(G)<1$ for two nonparallel
marks, since parallel edges cannot occur together. We may restrict
to their common block by Lemma~\ref{lem:blocks}. Choose arbitrarily
large $\lambda\in\Lambda$. For sufficiently large such $\lambda$,
Lemma~\ref{lem:core} gives $Q(H_\lambda)<1$ and all the hypotheses
of Lemma~\ref{lem:complete} hold. Keeping this $\lambda$ fixed, choose
$h$ large enough to retain the strict inequality in the completed
graph. This contradicts the second assertion.
\end{proof}

\Needspace{20\baselineskip}

\end{document}